\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage{alltt}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={First and last elements of linear extensions: proof of a conjecture of Chan and Pak},pdfauthor={Beno\^{\i}t Vignali},pdfkeywords={linear extensions, correlation inequalities, order polytope, Brunn-Minkowski inequality, formal verification, Lean 4}}

\newcommand{\zenodoDOI}{10.5281/zenodo.25254162}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem*{cpconj}{Conjecture (Chan--Pak~\cite[Conj.~8.1]{CP24})}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Up}{\mathrm{Up}}
\newcommand{\Down}{\mathrm{Down}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\vol}{\operatorname{vol}}

\title{First and last elements of linear extensions:\\ proof of a conjecture of Chan and Pak}
\author{Beno\^{\i}t Vignali\thanks{Independent researcher, France. ORCID \href{https://orcid.org/0009-0007-3541-4077}{0009-0007-3541-4077}.}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $P$ be a finite poset with $n\ge 2$ elements, $x$ a minimal element and $y\neq x$ a maximal element, and let $e(\cdot)$ denote the number of linear extensions. Chan and Pak conjectured that $e(P)\,e(P-x-y)\ge \tfrac12\, e(P-x)\,e(P-y)$. We prove the sharp form
\[
e(P)\,e(P-x-y)\;\ge\;\frac{n}{2(n-1)}\;e(P-x)\,e(P-y),
\]
with equality if and only if $x\prec y$ and neither $x$ nor $y$ is comparable to any other element. Equivalently, in a uniformly random linear extension, the events ``$x$ comes first'' and ``$y$ comes last'' satisfy $\P[\text{both}]\ge\frac{n}{2(n-1)}\P[x\text{ first}]\,\P[y\text{ last}]$. The proof combines the order polytope, the Brunn--Minkowski inequality and an elementary integral inequality. It has been formally verified in Lean~4, equality cases included. For incomparable $x$ and $y$, we show that the two events can still be negatively correlated, and we conjecture the optimal constant.
\end{abstract}



\section{Introduction}

For a finite poset $P=(X,\prec)$ with $n=|X|$ elements, let $e(P)$ be its number of linear extensions, with $e(\varnothing)=1$, and let $P-z$ be the induced subposet on $X\setminus\{z\}$. Correlation inequalities for linear extensions compare such counts for a poset and its subposets; see Chan and Pak~\cite{CP24} and the references there. For two distinct minimal elements $x,y$, Fishburn's inequality~\cite{Fis84} and a theorem of Chan and Pak~\cite[Thm.~1.1]{CP24} give
\[
\frac{n}{n-1}\;\le\;\frac{e(P)\,e(P-x-y)}{e(P-x)\,e(P-y)}\;\le\;2 .
\]
When $x\in\min(P)$ and $y\in\max(P)$ with $x\neq y$, the lower bound reverses direction~\cite[\S9.8]{CPP23}, \cite[(8.5)]{CP24}:
\begin{equation}\label{eq:upper}
R(P;x,y):=\frac{e(P)\,e(P-x-y)}{e(P-x)\,e(P-y)}\;\le\;\frac{n}{n-1}.
\end{equation}
Chan and Pak asked for a lower bound~\cite[\S8.8]{CP24}. For the disjoint union $P=C_{n-2}+C_2$ of two chains, with $C_2=\{x\prec y\}$, one has $R=\frac{n}{2(n-1)}$. They conjectured that this example is the worst case:

\begin{cpconj}
For $x\in\min(P)$ and $y\in\max(P)$ with $x\neq y$, $R(P;x,y)\ge \tfrac12$.
\end{cpconj}

They call it ``very speculative'' and suggest checking it computationally~\cite[\S8.10]{CP24}. We prove it in sharp form. Write $\Up(x)=\{z: x\prec z\}$ and $\Down(y)=\{z:z\prec y\}$.

\begin{theorem}\label{thm:main}
Let $P$ be a finite poset with $n\ge2$ elements, $x\in\min(P)$, $y\in\max(P)$, $x\neq y$. Then
\[
e(P)\,e(P-x-y)\;\ge\;\frac{n}{2(n-1)}\;e(P-x)\,e(P-y).
\]
Equality holds if and only if $\Up(x)=\{y\}$ and $\Down(y)=\{x\}$, that is, $x\prec y$ and neither $x$ nor $y$ is comparable to any other element.
\end{theorem}

In probabilistic terms, for a uniformly random linear extension,
\[
\P[x\text{ first},\,y\text{ last}]\;\ge\;\frac{n}{2(n-1)}\;\P[x\text{ first}]\;\P[y\text{ last}].
\]
Together with~\eqref{eq:upper}, the normalised ratio $r:=\frac{n-1}{n}R$ always lies in $[\frac12,1]$. This is Fishburn's normalisation, and $r$ is invariant under adding disjoint components that contain neither $x$ nor $y$ (Remark~\ref{rem:incomp}). The conjecture is therefore equivalent to the sharp bound of Theorem~\ref{thm:main}: apply it to $P$ with $M-n$ isolated points added and let $M\to\infty$.

The proof reduces the four counts to integrals over the order polytope of $P-x-y$ (Section~\ref{sec:red}), and then applies a two-dimensional integral inequality for quasi-concave functions (Lemma~\ref{lem:key}). Section~\ref{sec:eq} characterises equality, Section~\ref{sec:lean} describes the formal verification, and Section~\ref{sec:rem} discusses incomparable pairs.

\section{Reduction to the order polytope}\label{sec:red}

Let $Q=P-x-y$ and $N=|Q|=n-2$. If $N=0$, then $R=1$ when $x\prec y$ and $R=2$ otherwise, while $\frac{n}{2(n-1)}=1$; the theorem holds. Assume $N\ge1$.

Let $U=\Up(x)\cap Q$, an up-set of $Q$, and $D=\Down(y)\cap Q$, a down-set of $Q$. For a finite poset $S$ let $\mathcal O(S)=\{\lambda\in[0,1]^S:\lambda_s\le\lambda_t \text{ whenever } s\prec t\}$ be its order polytope. Then $e(S)=|S|!\,\vol\mathcal O(S)$~\cite{Sta86}. Let $\lambda$ be uniform on $\mathcal O(Q)$, and put
\[
c(\lambda)=\min_{u\in U}\lambda_u\quad(c=1\text{ if }U=\varnothing),\qquad h(\lambda)=\max_{d\in D}\lambda_d\quad(h=0\text{ if }D=\varnothing).
\]
Since $x$ is minimal and $y$ is maximal, every relation of $P$ involving $x$ or $y$ is of the form $x\prec u$ with $u\in U$, $d\prec y$ with $d\in D$, or $x\prec y$. So, within $[0,1]^P$, the only constraints of $\mathcal O(P)$ involving $\lambda_x,\lambda_y$ are $\lambda_x\le c$, $\lambda_y\ge h$, and $\lambda_x\le\lambda_y$ if $x\prec y$. Hence
\[
\frac{\vol\mathcal O(P-y)}{\vol\mathcal O(Q)}=\E[c],\qquad
\frac{\vol\mathcal O(P-x)}{\vol\mathcal O(Q)}=\E[1-h],\qquad
\frac{\vol\mathcal O(P)}{\vol\mathcal O(Q)}=\E[\,|F|\,],
\]
where $|F|$ is the area of the fibre $F=\{(a,b)\in[0,1]^2: a\le c,\ b\ge h\}$, intersected with $\{a\le b\}$ when $x\prec y$. (If $x\prec u\prec y$ for some $u$, then $c\le h$ and the constraint $a\le b$ is automatic.) Using the factorials,
\begin{equation}\label{eq:ratio}
R(P;x,y)=\frac{n}{n-1}\cdot\frac{\E[\,|F|\,]}{\E[c]\,\E[1-h]}.
\end{equation}
Define $V(a,b)=\P[c\ge a,\ h\le b]$ for $(a,b)\in[0,1]^2$. By Fubini,
\[
\E[c]=\int_0^1V(a,1)\,da,\qquad \E[1-h]=\int_0^1V(0,b)\,db,\qquad
\E[\,|F|\,]\;\ge\;\iint_{a\le b}V(a,b)\,da\,db,
\]
with equality in the last relation when $x\prec y$. Both $\E[c]$ and $\E[1-h]$ are positive. By~\eqref{eq:ratio}, Theorem~\ref{thm:main} follows from Lemma~\ref{lem:key} below, applied to this $V$.

\section{An integral inequality for quasi-concave functions}

\begin{lemma}\label{lem:key}
Let $V:[0,1]^2\to[0,1]$ be measurable and satisfy:
\begin{enumerate}
\item[(i)] $V$ is non-increasing in $a$ and non-decreasing in $b$;
\item[(ii)] $V(0,1)=1$;
\item[(iii)] for every $\tau\in[0,1)$ the set $R_\tau=\{V>\tau\}$ is convex.
\end{enumerate}
Then
\[
\iint_{a\le b}V(a,b)\,da\,db\;\ge\;\frac12\int_0^1V(a,1)\,da\int_0^1V(0,b)\,db.
\]
\end{lemma}

\begin{proof}
For $\tau\in[0,1)$ let $X_\tau=|\{a:V(a,1)>\tau\}|$ and $Y_\tau=|\{b:V(0,b)>\tau\}|$. By (i) and (ii) these sets are intervals containing $[0,X_\tau)$ and $(1-Y_\tau,1]$. We claim
\begin{equation}\label{eq:triangle}
|R_\tau\cap\{a\le b\}|\;\ge\;\tfrac12\,X_\tau Y_\tau .
\end{equation}
This is trivial if $X_\tau Y_\tau=0$. Otherwise, for $0<\varepsilon<\min(X_\tau,Y_\tau)$, the points $(0,1)$, $(X_\tau-\varepsilon,1)$ and $(0,1-Y_\tau+\varepsilon)$ lie in $R_\tau$. By (iii), so does the triangle they span. Its three vertices satisfy $a\le b$, so the triangle lies in the half-plane $\{a\le b\}$. Its area is $\frac12(X_\tau-\varepsilon)(Y_\tau-\varepsilon)$; let $\varepsilon\to0$.

By the layer-cake representation~\cite[Thm.~1.13]{LL01}, the left side of the lemma is $\int_0^1|R_\tau\cap\{a\le b\}|\,d\tau$, while $\int_0^1V(a,1)\,da=\int_0^1X_\tau\,d\tau$ and $\int_0^1V(0,b)\,db=\int_0^1Y_\tau\,d\tau$. Both $\tau\mapsto X_\tau$ and $\tau\mapsto Y_\tau$ are non-increasing, so Chebyshev's integral inequality on $[0,1]$ holds:
\begin{equation}\label{eq:cheb}
\int_0^1 X_\tau Y_\tau\,d\tau-\int_0^1 X_\tau\,d\tau\int_0^1 Y_\tau\,d\tau=\frac12\int_0^1\!\!\int_0^1(X_s-X_t)(Y_s-Y_t)\,ds\,dt\;\ge\;0 .
\end{equation}
Combined with~\eqref{eq:triangle}, this proves the lemma.
\end{proof}

\begin{proof}[Proof that $V$ satisfies (i)--(iii)]
Let $V(a,b)=\P[c\ge a,h\le b]$ as above. Property (i) is clear, and (ii) holds because $c\ge0$ and $h\le1$. Property (iii) is an instance of Brunn's concavity principle. Let
\[
K(a,b)=\mathcal O(Q)\cap\{\lambda_u\ge a\ \forall u\in U\}\cap\{\lambda_d\le b\ \forall d\in D\},
\]
so that $V=\vol K/\vol\mathcal O(Q)$. These sets are compact and convex, and $\theta K(p)+(1-\theta)K(p')\subseteq K(\theta p+(1-\theta)p')$ for $\theta\in[0,1]$. If $V(p),V(p')>\tau\ge0$, both sets have positive volume. The Brunn--Minkowski inequality in $\mathbb R^N$~\cite{Gar02} then gives
\[
\vol K(\theta p+(1-\theta)p')^{1/N}\ge\theta\vol K(p)^{1/N}+(1-\theta)\vol K(p')^{1/N}\ge\min\bigl(\vol K(p),\vol K(p')\bigr)^{1/N}.
\]
Hence $V(\theta p+(1-\theta)p')\ge\min(V(p),V(p'))>\tau$. (Alternatively, Pr\'ekopa's theorem~\cite{Pre73} shows that $V$ is log-concave.) Finally, $V$ is measurable: each $R_\tau$ with $\tau\in[0,1)$ is convex, and the other superlevel sets are $\varnothing$ or $[0,1]^2$.
\end{proof}

This proves the inequality of Theorem~\ref{thm:main}.

\section{Equality}\label{sec:eq}

\emph{An auxiliary fact.} If $U\neq\varnothing$, the law of $c$ is absolutely continuous, since $\P[c\in E]\le\sum_{u\in U}\P[\lambda_u\in E]$. Moreover $G(a)=\P[c\ge a]$ decreases strictly from $1$ to $0$ on $[0,1]$: for $0\le\alpha<\beta\le1$ the set $\alpha+(\beta-\alpha)\mathcal O(Q)\subseteq\mathcal O(Q)$ has positive volume, and $c\in[\alpha,\beta]$ on it. So $\tau\mapsto X_\tau=G^{-1}(\tau)$ is strictly decreasing. Similarly, if $D\neq\varnothing$, then $\tau\mapsto Y_\tau$ is strictly decreasing, with values in $(0,1)$ for $\tau\in(0,1)$.

\emph{Step 1: $x\prec y$.} Suppose $x\parallel y$, and let $P^+$ be $P$ with the relation $x\prec y$ added. This is a poset in which $x$ is still minimal and $y$ still maximal, and the transitive closure adds no other relation. Moreover $e(P^+-x)=e(P-x)$, $e(P^+-y)=e(P-y)$ and $e(P^+-x-y)=e(Q)$. Also $e(P^+)<e(P)$, because $P$ has a linear extension with $y$ before $x$: a linear extension of $D$, then $y$, then $x$, then a linear extension of $Q\setminus D$. This is valid because $D=\Down(y)$ is a down-set of $Q$ and, since $x\parallel y$, $x$ lies below no element of $D$. Hence $R(P)>R(P^+)\ge\frac{n}{2(n-1)}$.

\emph{Step 2: $U=\varnothing$ or $D=\varnothing$.} Let $x\prec y$. If $U$ and $D$ are both nonempty, then $X$ and $Y$ are strictly decreasing, so $(X_s-X_t)(Y_s-Y_t)>0$ for all $s\neq t$, and~\eqref{eq:cheb} is strict.

\emph{Step 3: $U=D=\varnothing$.} Suppose $U=\varnothing$ and $D\neq\varnothing$. Then $V(a,b)=\P[h\le b]$, so $X_\tau=1$ and $R_\tau=[0,1]\times(1-Y_\tau,1]$ for $\tau\in(0,1)$. Hence $|R_\tau\cap\{a\le b\}|=Y_\tau-\frac12Y_\tau^2>\frac12Y_\tau$, since $0<Y_\tau<1$, and~\eqref{eq:triangle} is strict. The case $D=\varnothing\neq U$ is symmetric, by the reflection $(a,b)\mapsto(1-b,1-a)$. So equality forces $U=D=\varnothing$.

Conversely, if $U=D=\varnothing$ and $x\prec y$, then $V\equiv1$ and both sides of the lemma equal $\frac12$. Since $x$ is minimal and $y$ maximal, $U=D=\varnothing$ together with $x\prec y$ means exactly $\Up(x)=\{y\}$ and $\Down(y)=\{x\}$. \qed

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main}, including the characterisation of the equality cases, has been formally verified in Lean~4 (toolchain \texttt{v4.36.0}) with the Mathlib library (tag \texttt{v4.36.0}). The formal statements are in Appendix~\ref{app:lean}. They concern an arbitrary finite type with a partial order, a minimal element $x$ and a maximal element $y\neq x$; there, $e(S)$ is the number of bijections $g:S\to\{0,\dots,|S|-1\}$ such that $g(i)<g(j)$ whenever $i\prec j$.

The formal proof follows the argument above. It includes Stanley's formula $e(S)=|S|!\vol\mathcal O(S)$, the three volume computations of the reduction, Lemma~\ref{lem:key} and Chebyshev's inequality. Mathlib does not contain the Brunn--Minkowski inequality. J.~Ho's repository~\cite{Ho25} proves it in the additive form, for subsets of $\mathbb R^{d+1}$ with $A+B$ measurable. We instead derive the multiplicative form $\vol(\theta A+(1-\theta)B)\ge\vol(A)^\theta\vol(B)^{1-\theta}$, for nonempty compact sets, directly from Ho's Pr\'ekopa--Leindler inequality for indicator functions. Either form suffices, since only $V(\theta p+(1-\theta)p')\ge\min(V(p),V(p'))$ is used. Ho's code is included under its Apache~2.0 licence, with a few syntactic changes for the newer Lean version.

For the equality cases, the formal proof makes the three volume computations exact and proves strict forms of Lemma~\ref{lem:key}. It separates four cases, according to whether $x$ and $y$ are comparable to elements of $Q$. The strict inequalities come from small boxes of positive volume inside the order polytope. Lean reports that both final theorems depend only on its standard axioms: propositional extensionality, choice and quotient soundness.

The development has about 2\,600 lines of our own and 1\,100 lines adapted from~\cite{Ho25}. It contains no \texttt{sorry} and no \texttt{native\_decide}. Every module was replayed by Lean's \texttt{leanchecker}, also in its paranoid mode. The two final theorems, with everything they depend on, were exported and accepted by three independent type checkers: nanoda, run with only the three standard axioms permitted, con-ron and con-leche. The archive~\cite{Zen} contains the sources, a file \texttt{Audit.lean} that prints the axioms, and instructions for these checks.

\section{Incomparable pairs}\label{sec:rem}

\begin{remark}[Incomparable pairs]\label{rem:incomp}
If $x\parallel y$, Step~1 shows $R(P;x,y)>\frac{n}{2(n-1)}$. One might hope for $R\ge1$ in this case, that is, a positive correlation between ``$x$ first'' and ``$y$ last''. This fails. Let $P=P_0+B$ be a disjoint union with $x,y\in P_0$, $|P_0|=n_0$ and $|P|=M$. Since $e(P_0+B)=\binom M{n_0} e(P_0)e(B)$, one has $R(P)=R(P_0)\,\frac{M(n_0-1)}{n_0(M-1)}$; in particular $r$ is invariant. For the four-element poset $P_0=\{x\prec w,\ z\prec y,\ z\prec w\}$, $R(P_0)=\frac54$. With $13$ isolated points added, $R=\frac{255}{256}<1$. (This also follows from the equality conditions of Chan and Pak for the generalised Fishburn inequality~\cite[Thm.~4.5]{CP26}, applied to the singletons $\{x\}$ and $\{y\}$: since $x$ and $y$ lie in the same connected component of the comparability graph of $P_0$, the normalised ratio of $P_0$ is strictly less than $1$.) Exhaustive enumeration up to $8$ elements and a simulated-annealing search up to $20$ elements suggest the following.
\end{remark}

\begin{conjecture}\label{conj:incomp}
If $x\in\min(P)$, $y\in\max(P)$ and $x\parallel y$, then $\frac{n-1}{n}R(P;x,y)\ge\frac{25}{27}$, with equality for instance for $K_{3,3}$ minus the edge $xy$.
\end{conjecture}

Here is a family that attains this value. Let $x\parallel y$ and $Q=D\oplus U$ (ordinal sum), with $|D|=k$, $|U|=m$, where in $P$ the element $x$ lies below exactly the elements of $U$ and $y$ above exactly the elements of $D$. Inserting $x$ and $y$ into a linear extension of $Q$ gives $e(P)=((k+1)(m+1)+1)\,e(Q)$, $e(P-x)=(m+1)\,e(Q)$ and $e(P-y)=(k+1)\,e(Q)$, whatever the internal orders of $D$ and $U$. Hence
\[
\frac{n-1}{n}R=\Bigl(1+\frac1{(k+1)(m+1)}\Bigr)\frac{k+m+1}{k+m+2}.
\]
With $s=k+m+2$ and $(k+1)(m+1)\le s^2/4$, this is at least $(1+4/s^2)(s-1)/s$, and
\[
\Bigl(1+\frac4{s^2}\Bigr)\frac{s-1}{s}-\frac{25}{27}=\frac{(s-6)^2(2s-3)}{27s^3}\;\ge\;0 ,
\]
so the minimum over the family is $\frac{25}{27}$, attained exactly when $k=m=2$, for instance by $K_{3,3}$ minus the edge $xy$ (when $D$ and $U$ are antichains).

\paragraph{Computations.} The inequality and the equality characterisation were checked in exact arithmetic for all naturally labelled posets with at most $8$ elements, which include every isomorphism type ($2\,800\,472$ posets and $26\,338\,658$ triples $(P,x,y)$ for $n=8$), and by simulated annealing for $n\le20$. The computations are not used in the proof.

\paragraph{Data availability.} The Lean formalisation and the enumeration code are archived on Zenodo~\cite{Zen}.

\paragraph{Use of AI.} The proof, the Lean formalisation and the text were produced with an AI system (Claude Opus~5.5, Anthropic), under the author's direction. The text was then checked in two further AI reviews (ChatGPT, OpenAI; Claude Opus, Anthropic). The note has not been reviewed by a human specialist; the proof is checked by the formal verification of Section~\ref{sec:lean}.

\appendix
\section{Formal statements}\label{app:lean}

The final theorems, in the files \texttt{CP/BMDerive.lean} and \texttt{CP/Equality.lean}, read as follows. Here \texttt{numLE s} is the number of linear extensions of the subposet on \texttt{s}, and \texttt{sQ xm ym} is the set of all elements other than \texttt{xm} and \texttt{ym}.

\begin{alltt}\small
variable \{\(\alpha\) : Type u\} [Fintype \(\alpha\)] [DecidableEq \(\alpha\)] [PartialOrder \(\alpha\)]

def LinExt (s : Finset \(\alpha\)) : Type u :=
  \{g : s \(\simeq\) Fin s.card // \(\forall\) i j : s, (i : \(\alpha\)) < j \(\to\) g i < g j\}
noncomputable def numLE (s : Finset \(\alpha\)) : \(\mathbb{N}\) := Nat.card (LinExt s)

theorem chan_pak_8_1_unconditional \{xm ym : \(\alpha\)\}
    (hxy : xm \(\neq\) ym) (hmin : \(\forall\) p : \(\alpha\), \(\neg\) p < xm) (hmax : \(\forall\) p : \(\alpha\), \(\neg\) ym < p) :
    (Fintype.card \(\alpha\) : \(\mathbb{R}\)) / (2 * ((Fintype.card \(\alpha\) : \(\mathbb{R}\)) - 1)) *
        ((numLE (Finset.univ.erase xm) : \(\mathbb{R}\)) * numLE (Finset.univ.erase ym))
      \(\le\) (numLE (Finset.univ : Finset \(\alpha\)) : \(\mathbb{R}\)) * numLE (sQ xm ym)

theorem chan_pak_8_1_eq_iff \{xm ym : \(\alpha\)\} (hxy : xm \(\neq\) ym)
    (hmin : \(\forall\) p : \(\alpha\), \(\neg\) p < xm) (hmax : \(\forall\) p : \(\alpha\), \(\neg\) ym < p) :
    (Fintype.card \(\alpha\) : \(\mathbb{R}\)) / (2 * ((Fintype.card \(\alpha\) : \(\mathbb{R}\)) - 1)) *
        ((numLE (Finset.univ.erase xm) : \(\mathbb{R}\)) * numLE (Finset.univ.erase ym))
      = (numLE (Finset.univ : Finset \(\alpha\)) : \(\mathbb{R}\)) * numLE (sQ xm ym) \(\leftrightarrow\)
      (xm < ym \(\wedge\) (\(\forall\) z : \(\alpha\), xm < z \(\to\) z = ym) \(\wedge\) (\(\forall\) z : \(\alpha\), z < ym \(\to\) z = xm))
\end{alltt}

\end{document}